\documentclass[11pt,letterpaper]{article}
\usepackage{xcolor}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,hypertexnames=false]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\hypersetup{pdftitle={The total number of cycles of a Sukhatme permutation},pdfauthor={Christopher D. Long}}
\title{The total number of cycles of a Sukhatme permutation}
\author{Christopher D. Long}
\date{1 December 2026}
\hypersetup{allcolors=blue!50!black}
\begin{document}
\maketitle
\begin{abstract}
For a Luce permutation with the standard Sukhatme weights
$n,n-1,\ldots,1$, let $K_n$ count all cycles. We prove that its law is
within vanishing total variation of the Poisson law of parameter
$c\log n$, where $c=1.6408032948\ldots$.
Both the mean and the variance are asymptotic to $c\log n$,
and a uniform lattice local central limit theorem holds.
The coefficient consists of one from a conditionally uniform permutation
and the sum of the known fixed-length endpoint coefficients.
The proof bounds long cycles avoiding that uniform permutation by marking
the edge into the largest terminal label on each dyadic scale.
A simultaneous insertion estimate then handles a growing number of specified
clock ranks, including consecutive ranks. The same results hold for every
fixed power of the Sukhatme weights, with an explicit power-dependent constant.
\end{abstract}

\section{The distribution of the total count}
A Luce permutation orders independent exponential clocks, one per label,
with prescribed positive rates. The standard Sukhatme rates on labels
$1,\ldots,n$ are $n,n-1,\ldots,1$. Chatterjee, Diaconis and Kim
\cite[p.~140]{CDK} asked for the distribution of the number of cycles;
Borga, Chatterjee and Diaconis \cite[\S5.2]{BCD} singled out the
Sukhatme weights in their discussion of fixed points and joint cycle
counts. Write $K_n$ for the total number of cycles, including fixed points.
For a density $p$, write $p^{*r}$ for its $r$-fold convolution. Define
\begin{equation}\label{eq:constant}
 p(x)=\exp(x-e^x),\qquad b_r=\frac{p^{*r}(0)}{r},\qquad
 B=\sum_{r=1}^{\infty}b_r,\qquad c=1+B .
\end{equation}
Here $b_1=e^{-1}$. Section~\ref{sec:core} proves exponential summability.
Let $\varphi(x)=e^{-x^2/2}/\sqrt{2\pi}$ and let $d_{\rm TV}$ denote
total-variation distance.
\begin{theorem}\label{thm:main}
For the standard Sukhatme rates put $L=\log n$ and $\mu_n=cL$.
Then
\begin{align}
 \mathbb E K_n&=\mu_n+O(\log L),&
 \operatorname{Var}K_n&=\mu_n+O(\sqrt L\log L),\label{eq:meanvar}\\
 \frac{K_n-\mu_n}{\sqrt{\mu_n}}&\ \Longrightarrow\ \mathcal N(0,1),&
 \frac{K_n}{L}&\ \longrightarrow\ c \quad\text{in }L^2.\label{eq:normal}
\end{align}
In addition,
\begin{align}
 \sup_{j\in\mathbb Z}\left|
 \sqrt{\mu_n}\,\mathbb P(K_n=j)
 -\varphi\left(\frac{j-\mu_n}{\sqrt{\mu_n}}\right)\right|&\longrightarrow0 ,
 \label{eq:local}\\
 d_{\rm TV}\big(\mathcal L(K_n),\mathrm{Poisson}(\mu_n)\big)&\longrightarrow0 .
 \label{eq:tv}
\end{align}
The Poisson approximation also holds with the exact mean $\mathbb E K_n$.
All error bounds are as $n\to\infty$.
\end{theorem}
The coefficient $c$ belongs to the total count. For each fixed $r$, the
mean number of cycles of length $r$ is asymptotic to $b_r\log n$.
Sellke and Wang \cite[Corollary~1.9]{SW} obtain joint central limit laws
for each fixed list of lengths. The endpoint trace and moving logarithmic
window estimates in \cite{Short} also give the leading fixed-length
factorial moments. Summing the fixed-length coefficients accounts for
$B\log n$. Another $\log n$ comes from cycles meeting a set of marked
labels. The uniform-component identity of \cite[\S6]{Marks} identifies
that contribution. The comparable-rate estimates of \cite{Comparable}
have a fixed bound on the rate ratio; here that ratio is $n$.

We give the cycle-mass bounds in Section~\ref{sec:shells}. They reduce
the unmarked count, in mean square on the fluctuation scale, to cycles
with length at most $\lceil L^2\rceil$ in a specified range of labels.
Section~\ref{sec:core} compares the factorial moments of this aggregate
statistic to those of a Poisson variable. The gap-insertion argument
builds on the exponential spacings and joint-insertion approach in
\cite[\S6.2]{SW}; we keep explicit control when the number of prescribed
ranks grows with $n$. Section~\ref{sec:finish} combines the two
contributions and proves the local and total-variation assertions.
Section~\ref{sec:powers} gives the fixed-power extension. All estimates needed for the ordinary and fixed-power theorems are proved here.
\section{Marking on dyadic shells and trimming the red-free count}
\label{sec:shells}

We use terminal coordinates. Multiplication of all rates by a common
constant allows us to take independent clocks $X_i$ of rates $i$,
$1\le i\le n$, with permutation
\[
 \tau(i)=1+\#\{j:X_j>X_i\}.
\]
Conjugation by reversal preserves the total cycle count $K_n$.
Conditional on the clocks, give label $i$ a red mark with probability
$\tfrac13 e^{-(n-i)X_i}$, independently between labels. Write $D$ for
the number of cycles of $\tau$ containing no red label. Denote cycles by
$C$ and their physical lengths, in the original permutation, by $|C|$.
We assume $n$ is sufficiently large and set
\[
 L=\log n,\quad A=\lceil e^{L^{1/4}}\rceil,\quad
 T=\lfloor n/A\rfloor,\quad R=\lceil L^2\rceil .
\]
Let $J$ count all cycles of length at most $R$ whose labels all lie in
$[A,T]$.

\paragraph{A conditional uniform permutation.}
Consider a marking experiment with eligible labels of rates $i\le b$,
where $b$ is the common rate. Use conditional marking probability
$c e^{-(b-i)X_i}$ for a constant $0<c\le1$. The joint subdensity of a
mark and a clock value $x$ is $c i e^{-b x}\,dx$. Hence marks on different
labels are independent Bernoulli variables of means $ci/b$, and conditional
on the mark set the marked clocks are iid of rate $b$. The same argument
allows several mutually exclusive colors with constants $c_j$ summing
to at most one: conditional on the colored label sets, the clocks of
their union are iid of rate $b$. Fix the colored label sets, the labeled
clocks outside their union, and the ordered \emph{unlabeled} clocks
inside it. The bijection assigning the marked labels to their marked
target ranks is uniform under this conditioning.

Delete the outgoing edge from every marked label. Apart from unmarked
directed cycles, the resulting graph is a collection of disjoint paths
from marked target ranks to marked labels, allowing a path consisting
of one vertex. Every marked target rank starts exactly one path. The
paths and their physical vertex sets are fixed by the conditioning just
described. Restoring the deleted edges makes a uniform permutation of
the paths, and each path cycle represents one original cycle meeting
the marks. In particular, deleting just the outgoing edges from red
labels gives $K_n=D+K(U_N)$, where $U_N$ is conditionally uniform on
the $N$ paths and $N$ is the number of red labels. The convention for
$N=0$ is the empty permutation.

Here are two facts about the path permutation that we use repeatedly.
Declare $F$ paths forbidden by a rule depending only on the fixed
information. A given allowable path $i$ lies in a cycle avoiding all
forbidden paths with probability $1/(F+1)$. More generally, $s$
distinct allowable paths lie in \emph{distinct} such cycles with
probability $F!/(F+s)!$: on deleting every item except those $s$
paths and the forbidden ones, the induced permutation is uniform and
all $s$ selected items must be singletons. For nonnegative weights
$w_i$ on allowable paths, let $\mathcal I$ consist of the paths in
cycles avoiding forbidden paths and let $\mathcal G$ denote the fixed
information. Then
\begin{align}
 \mathbb E\!\left[\sum_{i\in\mathcal I}w_i
                \,\middle|\,\mathcal G\right]
   &=\frac{\sum_i w_i}{F+1},\label{eq:shell-weight-first}\\
 \mathbb E[(Y)_s\mid\mathcal G]
   &\le \frac{F!}{(F+s)!}
          \left(\frac{\sum_i w_i}{b_0}\right)^s,\qquad b_0>0 .
 \label{eq:shell-weight-factorial}
\end{align}
In the second line $Y$ counts any selection of cycles avoiding the
forbidden paths, each of total weight at least $b_0$, and
$(Y)_s=Y(Y-1)\cdots(Y-s+1)$. To prove the inequality, expand the
product of the total weights over each ordered tuple of distinct
selected cycles, taking one path from each cycle. The resulting ordered
paths are distinct and lie in distinct cycles avoiding the forbidden
paths. Removing the selection conditions gives the claimed bound.

\begin{lemma}[Cycle mass and sparse events in a small shell]
\label{lem:sukhatme-shell-mass}
For an integer $1\le h\le n/2$, let $\mathcal C_h$ comprise all cycles satisfying
$h/2<\max C\le h$. Then $\mathbb E\sum_{C\in\mathcal C_h}|C|=O(1)$
uniformly in $h,n$. For $s=1,2$ the following bounds hold with absolute
constants:
\begin{align*}
 \mathbb E\big(\#\{C\in\mathcal C_h: |C|>u\}\big)_s
    &\le C_s u^{-s} &&(u\ge1),\\
 \mathbb E\big(\#\{C\in\mathcal C_h: \min C<a\}\big)_s
    &\le C_s(a/h)^s &&(1\le a\le h).
\end{align*}
\end{lemma}

\begin{proof}
For this estimate alone, mark labels $i\le h$ with probability
$e^{-(h-i)X_i}$, conditionally independently given the clocks. These
local experiments can be taken independent of the red marks given the
clocks. The number of clocks exceeding $8/h$ has mean at most
$\sum_{i\ge1}e^{-8i/h}=1/(e^{8/h}-1)\le h/8$.
Except on a clock event of probability $O(e^{-c_1h})$, this number
is at most $h/2$. Under this bound, every clock assigned a target rank
greater than $h/2$ has value at most $8/h$. In each cycle in
$\mathcal C_h$ designate the source of the edge into $\max C$. This is
an eligible label, and its conditional chance of a mark is at least
$e^{-8}$. For $s$ distinct cycles the designated sources are distinct.
Conditional on \emph{all} clocks, all $s$ are marked with probability
at least $e^{-8s}$ on the good event.
Consequently the expected sum of any nonnegative weights determined by the clocks
over cycles, or ordered tuples of $s$ distinct cycles, is
bounded on the good event by $e^{8s}$ times its expectation restricted
to cycles meeting the marks. On the exceptional event the shell's
physical mass is at most $h$, and its counts of ordered $s$-tuples
are at most $h^s$.

Next use the coarser conditioning for the uniform path permutation.
Declare a path forbidden if it contains any label greater than $h$.
The total physical length of allowable paths is at most $h$.
We show $F\ge c_2 h$ except with probability $O(e^{-c_3h})$.
Fix $\delta=1/10$. Each of the first $2h$ clocks exceeds $\delta/h$
with probability at least $e^{-2\delta}>3/4$ (here $h$ is integer).
With probability $1-O(e^{-c_4h})$ at least $h$ clocks exceed this
threshold, by a Chernoff bound. All clocks of value at most
$\delta/h$ then have target ranks strictly greater than $h$.
Independently between labels, the events that $i\le h$ is marked
\emph{and} has clock at most $\delta/h$ have probabilities
$(i/h)(1-e^{-\delta})$. Their sum has mean at least
$h(1-e^{-\delta})/2$ and is at least $c_2h$ except with exponentially
small probability. A union bound for the two estimates suffices.
Each of these marked target ranks starts a distinct forbidden path.
Thus the claimed estimate on $F$ is a marginal bound, and $F$ itself
is fixed under the coarser conditioning.

Every shell cycle that meets the marks uses only allowable paths.
Use \eqref{eq:shell-weight-first} with their physical lengths to
obtain a conditional mass bound $h/(F+1)$. For long cycles use the
same weights in \eqref{eq:shell-weight-factorial} with $b_0=u$.
For cycles hitting $[1,a)$ give each allowable path weight equal to its
number of vertices in $[1,a)$; the weights sum to at most $a$ and each
selected cycle has weight at least one. Apply
\eqref{eq:shell-weight-factorial} with $b_0=1$.
The exceptional costs for both conditioning steps are
$O(h e^{-c h})$ for physical mass and $O_s(h^s e^{-c h})$ for
factorial moments. There are no long shell cycles for $h\le u$, and
for $h>u$ the latter cost is $O_s(u^{-s})$. It is also
$O_s((a/h)^s)$ when $a\ge1$. This proves the estimates.
\end{proof}

\begin{lemma}[Bulk cycles avoiding red]
\label{lem:sukhatme-bulk-mass}
For any integer $n/4\le h_*\le n/2$, the red-free cycles with
$\max C>h_*$ have expected total physical length $O(1)$. For their
number $Y_u$ of cycles of length greater than $u\ge1$,
$\mathbb E(Y_u)_s=O_s(u^{-s})$ for $s=1,2$.
Their total number has bounded second moment.
\end{lemma}

\begin{proof}
Use two disjoint colors at common rate $n$: conditionally on $X_i$
assign label $i$ red or blue, each with probability
$p_i(X_i)=\tfrac13 e^{-(n-i)X_i}$, and otherwise leave it uncolored.
This preserves the red law. If red marks have already been sampled,
assign blue to each nonred label with conditional probability
$p_i(X_i)/(1-p_i(X_i))$, independently given the clocks and red set.

The count of clocks greater than $16/n$ has mean at most $n/16$.
With probability $1-O(e^{-cn})$ it is at most $n/4$. On that clock
event the source targeting the maximum of a bulk cycle has clock at
most $16/n$. Given the clocks and that a specified tuple of distinct
cycles avoids red, each designated source has probability at least
$e^{-16}/3$ of being blue, independently between the specified
cycles. The same holds after conditioning on the entire red set for
cycles avoiding that set. Thus physical mass or ordered factorial
counts for bulk red-free cycles can be bounded by a constant times
the corresponding quantities for red-free cycles meeting blue, with
exceptional costs $O_s(n^s e^{-cn})$ (take $s=1$ for mass).

Now fix the colored label sets, the clocks outside their union, and
the ordered unlabeled clocks inside their union. The path permutation
on the union is uniform. A path is forbidden if its terminal marked
source is red. Each marked vertex is the end of one path, so $F$ is
exactly the number of red labels, a sum of independent Bernoulli
variables of means $i/(3n)$. Its mean is $(n+1)/6$, and
$\mathbb P(F<c n)=O(e^{-c'n})$ for a suitable $c>0$. The total
allowable weight with physical length weights is at most $n$.
Equations \eqref{eq:shell-weight-first} and
\eqref{eq:shell-weight-factorial} give the asserted mass bound and
the long-cycle factorial bounds, absorbing $n^s e^{-c'n}$ when
$u<n$ and using $Y_u=0$ otherwise. Applying the factorial bound with
physical weight threshold one to \emph{all} red-free cycles meeting
blue, followed by the same detection estimate, gives a bounded
second moment for the count including fixed points.
\end{proof}

\begin{proposition}[Trimming the cycles that avoid the uniform component]
\label{prop:trim}
For $D,J,L,A,T,R$ as above,
\[
 \|D-J\|_2=O\big(L^{1/4}+\log L+1\big).
\]
More generally, writing $D_{>u}$ for the red-free count of original
length greater than $u\ge1$, one has
$\mathbb E D_{>u}=O((1+L)/u)$ and
$\|D_{>u}\|_2=O((1+L)/\sqrt u)$.
\end{proposition}

\begin{proof}
Use shells with caps $h=1,2,4,\ldots,h_*$, where $h_*$ is the
largest power of two at most $n/2$. Then $n/4<h_*\le n/2$, and
the remaining cycles are in the bulk of
Lemma~\ref{lem:sukhatme-bulk-mass}. In each small shell we may bound
red-free counts by all counts. The identity $Y^2=(Y)_2+Y$ and the
two lemmas give an $O(u^{-1/2})$ bound on the $L^2$ norm of each
long-cycle count, and $O(u^{-1})$ on its expectation. Summation and
Minkowski's inequality give the two bounds for $D_{>u}$. In
particular $\|D_{>R}\|_2=O(1)$.

Every small-shell cycle count, including fixed points, has bounded
$L^2$ norm: use the crossing bound with $a=h$ and add at most one
cycle (the fixed point $h$) that can be missed. For $\max C>T$,
only $O(1+\log(n/T))$ small shells and the bulk can contribute,
giving red-free count of $L^2$ norm $O(1+\log A)$. For $\min C<A$,
the caps $h\le A$ contribute $O(1+\log A)$. On caps $h>A$ the
crossing factorial bounds give an $O((A/h)^{1/2}+A/h)$ bound in
$L^2$ per shell. This is summable over the remaining dyadic caps
with an absolute total bound. The bulk red-free count is bounded in
$L^2$ as well.

Finally, the cycles counted by $J$ which contain red inject into the
cycles of length at most $R$ of the uniform path permutation on the
red labels alone: each cycle containing red contracts to one cycle
of no greater length. For a uniform permutation on any number of
items, the mean of its count of cycles of length at most $R$ is at
most $H_R=\sum_{j=1}^R1/j$, and the second falling factorial moment is
at most $H_R^2$, by counting disjoint ordered cycles. Its $L^2$ norm
is therefore $O(1+\log R)$, also after mixing over the number of red
labels. Bounding $|D-J|$ by this count together with $D_{>R}$ and
the two red-free boundary counts gives
$O(1+\log R+\log A)=O(1+\log L+L^{1/4})$ in $L^2$.
\end{proof}
\section{The cycle count in a growing range of lengths}\label{sec:core}

In terminal coordinates let $X_a$, $1\le a\le n$, be independent
exponentials of rates $a$. Write
$\tau(a)=1+\#\{j:X_j>X_a\}$ for the rank counted from the largest clock.
Conjugating the usual Sukhatme permutation by reversal, and if necessary
inverting the permutation under the draw-order convention, preserves all
cycle lengths. Set
\[
 \begin{gathered}
 L=\log n,\quad A=\lceil\exp(L^{1/4})\rceil,\quad T=\lfloor n/A\rfloor,\\
 I=\{A,\ldots,T\},\qquad R=\lceil L^2\rceil .
 \end{gathered}
\]
Let $J$ count cycles of $\tau$ of length at most $R$ with all their
vertices in $I$. Put $p(x)=e^x\exp(-e^x)$, $b_r=p^{*r}(0)/r$, and
$B=\sum_{r\ge1}b_r$.

\begin{proposition}\label{prop:core}
The constant $B$ is positive and finite. One has
\[
 \begin{gathered}
 \mathbb E J=B\log((T+1)/A)+O(1)=BL+O(L^{1/4}),\\
 \operatorname{Var} J\sim BL,\qquad
 \frac{J-BL}{\sqrt{BL}}\ \Longrightarrow\ \mathcal N(0,1).
 \end{gathered}
\]
\end{proposition}

\subsection*{Insertion of a growing number of prescribed edges}

Let $\delta=A^{-1/8}$. For a sufficiently large absolute constant $C_0$
write $\eta=C_0\delta$ and, for $a,b\in I$, define
\[
 K(a,b)=\frac{a}{b^2}e^{-a/b},\qquad
 K_\pm(a,b)=(1\pm\eta)\frac{a}{b^2}\exp\{-(1\mp\eta)a/b\}.
\]
All matrices below are restricted to $I$ in both indices. Thus a path
exiting this interval contributes zero.

\begin{lemma}\label{lem:core-insertion}
Fix a positive integer $k$. For all sufficiently large $n$ and any $s\le
kR$ distinct sources $a_1,\ldots,a_s\in I$ and distinct targets
$b_1,\ldots,b_s\in I$, let $P=\mathbb P(\tau(a_i)=b_i,\ 1\le i\le s)$.
With $u_n=Cn\exp(-c\delta^2 A)$ one has
\[
 (1-2^s\sqrt{u_n})\prod_i K_-(a_i,b_i)
 \ \le P\le\prod_i K_+(a_i,b_i)+u_n .
\]
Sources and targets may overlap each other, and consecutive targets are
allowed.
\end{lemma}

\begin{proof}
Remove the $s$ prescribed source clocks and sort the background clocks in
increasing order. Denote its clock values by
$0=t_0<t_1<\cdots<t_{n-s}$. Set
$S(t)=\sum_{j\notin\{a_i\}}\mathbf 1_{\{X_j>t\}}$ and
$W(t)=\sum_{j\notin\{a_i\}}j\mathbf 1_{\{X_j>t\}}$.
For $b\in I$ use the two deterministic times $t_\pm=(1\pm4\delta)/b$.
At either time the geometric sum and its derivative give, uniformly,
\[
 \begin{aligned}
 \mathbb E S(t)&=t^{-1}\{1+O(t+e^{-nt})\}+O(s),\\
 \mathbb E W(t)&=t^{-2}\{1+O(t+(1+nt)e^{-nt})\}+O(s/t).
 \end{aligned}
\]
Indeed the deleted summands in the second formula are individually at
most $(et)^{-1}$. Here $t=O(A^{-1})$, $nt\ge A/2$, and $s/b=o(\delta)$.
A Bernoulli Chernoff bound shows that the survivor counts deviate from
their expectations by more than $\delta b$ with probability at most
$2e^{-c\delta^2 b}$. For the weighted sum and $|v|\le t/2$,
\[
 \log\mathbb E e^{v(W(t)-\mathbb EW(t))}
 \le C v^2\sum_{j\ge1}j^2e^{-jt/2}\le C v^2t^{-3}.
\]
This follows from $\log(1+y)\le y$ and the second-order exponential
remainder. Taking $v$ of either sign and size $c\delta/b$ gives the
same probability bound for deviations larger than $\delta b^2$.
Union over $b\in I$ and the two times. On the resulting good event of
probability at least $1-u_n$, for every $b\in I$ the two counts at
$t_-$ and $t_+$ bracket $[b-s-2,b+s+2]$, the larger count occurring
at $t_-$. Both weighted sums are $(1+O(\delta))b^2$.

In the full array the increasing-order position demanded by terminal
rank $b_i$ is $n+1-b_i$. From the sorted list of prescribed positions
one can read off the number $j$ of background clocks preceding each
prescribed clock. It must fall in $(t_j,t_{j+1})$. The number of background
clocks above either gap endpoint, with the endpoint excluded, differs
from $b_i$ by at most $s+1$. For large $n$ these gaps are strictly
interior. On the good event their two endpoints lie between
$(1-4\delta)/b_i$ and $(1+4\delta)/b_i$, and $W(t_j)=(1+O(\delta))b_i^2$
by monotonicity. These estimates hold for each demanded rank sharing
a gap.

Suppose $h_j$ prescribed clocks must enter gap $j$ in a specified order.
Given the background, their joint probability is the integral of their
exponential densities over the ordered simplex of volume
$(t_{j+1}-t_j)^{h_j}/h_j!$. Different gaps impose conditions on disjoint
source clocks. The normalized gaps $\xi_j=W(t_j)(t_{j+1}-t_j)$ are
independent rate-one exponentials conditional on the entire sequence of
background death labels. Indeed at each death the exponential waiting time
is independent of the chosen label given the surviving set, and the
remaining clocks restart. In particular, for the deterministic gap indices
and multiplicities specified by the demands,
\[
 Y=\prod_{j:h_j>0}\frac{\xi_j^{h_j}}{h_j!},\qquad
 \mathbb EY=1,\qquad \mathbb EY^2=\prod_j\binom{2h_j}{h_j}\le4^s.
\]
On the good event the conditional probability lies between
$Y\prod_i K_-(a_i,b_i)$ and $Y\prod_i K_+(a_i,b_i)$, by the endpoint
bounds on the densities and spacings. Its contribution on the complement
to the upper bound is at most $u_n$. For the lower bound use
$\mathbb E[Y;\mathrm{bad}]\le2^s\sqrt{u_n}$. No independence of the
good event and the gaps is needed.
\end{proof}

\subsection*{Killed traces and intersections of loops}

For a nonnegative matrix $F$ on $I$, put
$\Lambda(F)=\sum_{r=1}^R\operatorname{tr}(F^r)/r$. A sequence of $r$
vertices, including repetitions, contributes the product of its $r$
cyclic edge weights divided by $r$. For a simple loop this division counts
its cyclic rotations exactly once. Conjugating a matrix by the diagonal
matrix with entries $a^{1/2}$ leaves every closed product invariant.
For $K$ the conjugated matrix has entries
\[
 Q(a,b)=b^{-1}(a/b)^{3/2}e^{-a/b}.
\]
There are absolute constants $q<1$ and $C$ such that for all sufficiently
large $n$ the conjugates of $K$ and $K_\pm$ have row sums at most $q$
and entries at most $C/b$. To see this, extend the row sum to all
positive integer $b$. For $a\ge A$, the function
$x^{-1}(a/x)^{3/2}e^{-c a/x}$ on $x>0$ has integral
$c^{-3/2}\Gamma(3/2)$ and is unimodal with maximum $O(1/a)$ uniformly
for $c$ near one. The difference between its sum on the positive integers
and its integral is at most its total variation, $O(1/a)$. The allowed
prefactors tend to one and $\Gamma(3/2)=\sqrt\pi/2<1$.
Pointwise the absolute difference between the conjugates of $K_\pm$ and
$K$ is at most
$C\eta b^{-1}(a/b)^{3/2}(1+a/b)e^{-(a/b)/2}\le C\eta/b$.

For any such matrix $Q$ and $r\ge1$ the row bound and the final edge give
$(Q^r)(a,a)\le Cq^{r-1}/a$. In particular $\Lambda(F)=O(L)$. By
expanding the difference of two matrix powers and rotating each trace to
put the difference on the final edge, we obtain
\begin{equation}\label{eq:core-trace-stability}
 |\Lambda(K_\pm)-\Lambda(K)|
 \le C\eta\sum_{a\in I}a^{-1}\sum_{r\ge1}q^{r-1}=O(\eta L).
\end{equation}
The same estimate applies to the perturbations with parameter $O(1/A)$
used below.

In $\Lambda(F)$, the weight of walks visiting a given $a$ is at most
\[
 U(a)=\sum_{r\ge1}(Q^r)(a,a)\le C/a.
\]
In fact, marking one occurrence
of $a$ and rotating there cancels the divisor $r$. The weight of walks
with a repeated vertex is at most $\sum_a U(a)^2=O(A^{-1})$: mark two
ordered occurrences of the repeated vertex, rotate to the first, and
split into two nonempty rooted closed walks. Similarly the weight of a
pair of walks sharing a vertex is at most $\sum_a U(a)^2$. Therefore the
weight of ordered $k$-tuples of simple pairwise vertex-disjoint loops
differs from $\Lambda(F)^k$ by $O_k((1+L)^{k-1}/A)$. This follows by a
union bound over individual walks with a repetition and pairs with an
intersection. These arguments apply to each of $F=K,K_-,K_+$.

For fixed $k$, expand $(J)_k=J(J-1)\cdots(J-k+1)$ over ordered
$k$-tuples of distinct cycles. Distinct cycles in a permutation are
vertex-disjoint. Apply Lemma~\ref{lem:core-insertion} to their joint
demands, with $s\le kR$. There are at most $R^k n^{kR}$ tuples before
quotienting by rotations. Thus the total additive upper error from bad
backgrounds is at most $R^kn^{kR}u_n$, which is smaller than $L^{-m}$
for every fixed $m$: $kR\log n=O_k(L^3)$ whereas
$\delta^2 A=A^{3/4}$. The lower multiplicative error $2^{kR}\sqrt{u_n}$
is likewise negligible even after multiplication by $O_k((1+L)^k)$.
Using the intersection bounds and \eqref{eq:core-trace-stability} gives,
with $\lambda_n=\Lambda(K)$,
\begin{equation}\label{eq:core-factorials}
 \mathbb E(J)_k=\lambda_n^k+o(L^{-m})
 \qquad\text{for every fixed $k\ge1$ and $m>0$.}
\end{equation}

\subsection*{Identification of the intensity}

Let $H=[\log A,\log(T+1))$ and $V=|H|$. For the log increment
$w=\log(b/a)$ the continuum edge density is
$k_0(w)=e^{-w}\exp(-e^{-w})=p(-w)$. With $x_{r+1}=x_1$ set
\[
 I_r(V)=\int_{H^r}\prod_{j=1}^r k_0(x_{j+1}-x_j)\,dx_1\cdots dx_r.
\]
Partition $H$ into the cells $[\log a,\log(a+1))$, $a\in I$. For a cell
transition $a\to b$, the quantity $e^{x-y}$ lies between
$(a/b)(1-C/A)$ and $(a/b)(1+C/A)$. The width of the target cell is
$\log(1+1/b)=b^{-1}(1+O(A^{-1}))$. Uniformly in the two coordinates,
this width times $k_0(y-x)$ lies between the entries $K_-(a,b)$ and
$K_+(a,b)$ formed with parameter $\eta'=C'/A$. Integrating each closed
cell product with respect to the normalized uniform measure on each cell
therefore sandwiches $I_r(V)$ between the corresponding two matrix
traces, with the interval killing preserved at both ends. By
\eqref{eq:core-trace-stability} at parameter $\eta'$,
\[
 \left|\lambda_n-\sum_{r=1}^R I_r(V)/r\right|\le CL/A.
\]

To estimate the endpoint loss, tilt the step density by $e^{-w/2}$.
Writing $d=\Gamma(3/2)<1$ gives a bounded probability density
$g(w)=d^{-1}e^{-w/2}k_0(w)$ with finite first absolute moment. This
follows by substituting $u=e^{-w}$. The tilt cancels around a closed
walk, so each closed product of $r$ factors of $k_0$ equals $d^r$ times
the product for $g$. In particular
$k_0^{*r}(0)=p^{*r}(0)=d^r g^{*r}(0)\le d^r\|g\|_\infty$.
For $r\ge2$ integrate over the first $r-1$ increments, set the last to
minus their sum, and translate the starting point. The allowed length of
translations is $(V-\mathcal R)_+$, where $\mathcal R$ is the range
of the partial sums. The deficit from $V$ is at most the sum of the
absolute increments. For each of its $r$ terms the remaining convolution
of $r-1$ copies of $g$ is bounded by $\|g\|_\infty$. Consequently
\[
 0\le V p^{*r}(0)-I_r(V)
 \le d^r r\|g\|_\infty\int |w|g(w)\,dw .
\]
For $r=1$ the deficit is zero. These estimates give $0<B<\infty$,
$\sum_{r\le R} I_r(V)/r=VB+O(1+Vd^R)$, and hence
\begin{equation}\label{eq:core-intensity}
 \lambda_n=B\log((T+1)/A)+O(1)=BL+O(L^{1/4}).
\end{equation}

\begin{proof}[Proof of Proposition~\ref{prop:core}]
The factorial-moment estimate \eqref{eq:core-factorials} with $k=1,2$
gives $\mathbb E J=\lambda_n+o(1)$ and
$\operatorname{Var}J=\lambda_n+o(1)$. For any fixed integer $j$, expand
$(J-\lambda_n)^j$ in falling factorials. Its coefficients are polynomials
in $\lambda_n=O(L)$ of degree at most $j$. By
\eqref{eq:core-factorials}, the centered moment differs by $o(1)$ from
the corresponding centered moment of a Poisson variable with parameter
$\lambda_n$. Since $\lambda_n\to\infty$, the moments of the normalized
Poisson variables converge to the moments of the standard normal (by the
cumulant formula, for example). The normal law is moment determinate, so
$(J-\lambda_n)/\sqrt{\lambda_n}$ converges in distribution to that law.
Equation~\eqref{eq:core-intensity} permits the claimed centering and
scaling.
\end{proof}
\section{From the unmarked count to the total count}\label{sec:finish}
\begin{proof}[Proof of Theorem~\ref{thm:main}]
For the red marking in Section~\ref{sec:shells}, $N$ is a sum of independent
Bernoulli variables with probabilities $i/(3n)$, hence
$\mathbb EN=(n+1)/6$ and $\operatorname{Var}N\le n$.
Conditional on the red labels, the labeled unmarked clocks and the ordered
unlabeled red clocks, $D$ is measurable and the additional number of cycles
has the uniform-permutation count law on $N$ items. That law is the law of
$V_N=\sum_{j=1}^{N}Z_j$ for independent $Z_j$ of means
$\mathbb P(Z_j=1)=1/j$, with $Z_j$ Bernoulli: when the largest item is
inserted into a uniform permutation, exactly one of the $j$ equally likely
choices starts a new cycle. We may therefore realize $(D,N,K_n)$
in distribution as $(D,N,D+V_N)$ with the entire sequence $(Z_j)$
independent of $(D,N)$.

Put $m=\lfloor\mathbb EN\rfloor$ and $H_s=\sum_{j=1}^s 1/j$, including
$H_0=0$. On $|N-m|\le m/2$ the mean of the conditional increment
$|V_N-V_m|$ is $|H_N-H_m|\le 2|N-m|/m$. Its conditional second
moment is bounded by $|H_N-H_m|+|H_N-H_m|^2$. The complementary event
has exponentially small probability by Chernoff and the same second
moment is $O((1+\log n)^2)$. Consequently
\begin{equation}\label{eq:independent-core}
 \mathbb E|V_N-V_m|=O(n^{-1/2}),\qquad
 \mathbb E|V_N-V_m|^2=O(n^{-1/2}).
\end{equation}
This coupling is only for the count; no independence of $D$ and the
original marked permutation is assumed.

By Propositions~\ref{prop:trim} and~\ref{prop:core},
$(D-BL)/\sqrt L$ converges to $\mathcal N(0,B)$.
The uniform count $V_m$ has mean $H_m=L+O(1)$ and variance
$H_m-\sum_{j\le m}j^{-2}=L+O(1)$. The bounded independent summands
satisfy Lindeberg's condition. Independence of $D$ and $V_m$ on the
new realization, followed by \eqref{eq:independent-core}, gives the
central limit law in \eqref{eq:normal}.

To sharpen the moment errors, use the same two estimates with
$A=\lceil L^{64}\rceil$, $T=\lfloor n/A\rfloor$, and $R=\lceil L^2\rceil$.
The shell proof gives $\|D-J\|_2=O(1+\log A+\log R)=O(\log L)$.
Only the first two factorial moments are needed with this new cutoff.
In Lemma~\ref{lem:core-insertion}, $s\le2R$, $\delta=A^{-1/8}$, and
$\delta^2 A\ge L^{48}$ dominates $\log(R^2n^{2R})=O(L^3)$.
The trace perturbation for $k=1,2$ costs $O(\delta(1+L)^k)$ and the
intersection error is $O((1+L)^{k-1}/A)$. In particular the first
factorial-moment error is $o(L^{-1})$ and the second is $o(1)$.
The cell and boundary estimates still give
$\lambda_n=B\log((T+1)/A)+O(1)=BL+O(\log L)$.
It follows that $\mathbb EJ=\lambda_n+o(L^{-1})$ and
$\operatorname{Var}J=\lambda_n+o(1)$. The triangle inequality for the
$L^2$ norms of centered variables gives
$|\sqrt{\operatorname{Var}D}-\sqrt{\operatorname{Var}J}|\le\|D-J\|_2$.
Adding the independent $V_m$ and using \eqref{eq:independent-core}
proves \eqref{eq:meanvar}, and also the $L^2$ convergence in
\eqref{eq:normal}.

It remains to control lattice probabilities. The conditional uniform
count gives for $|u|\le\pi$
\[
 |\mathbb E e^{iuK_n}|
 \le \mathbb E\prod_{j\le N}|1+(e^{iu}-1)/j|
 \le C e^{-c_0 L\sin^2(u/2)}+e^{-c_1 n}
\]
for positive constants $c_0,c_1$. Indeed the squared modulus of a
Bernoulli characteristic function with mean $v$ is
$1-4v(1-v)\sin^2(u/2)$; on $N\ge n/12$ one has
$\sum_{j\le N}(1/j)(1-1/j)=L+O(1)$. For $s_n=\sqrt{\mu_n}$, the
characteristic functions of $(K_n-\mu_n)/s_n$ converge pointwise to
$e^{-t^2/2}$. On $|t|\le\pi s_n$ the preceding bound, at $u=t/s_n$,
is at most $C e^{-c_2 t^2}+e^{-c_1n}$. The integral of the last term
on this interval vanishes. Lattice inversion and the Gaussian Fourier
integral now give \eqref{eq:local}, uniformly in the integer $j$.

The Poisson law of parameter $\mu_n$ satisfies the same local normal
approximation by Stirling's formula on bounded standardized intervals.
Summing the local discrepancies over $|j-\mu_n|\le M s_n$ gives $o(1)$
for fixed $M$. Both tails tend to zero as $M\to\infty$ by the two
central limit laws. This proves \eqref{eq:tv}. Replacing $\mu_n$ by
$\mathbb EK_n=\mu_n+o(s_n)$ gives the same conclusion: the two Poisson
laws have Hellinger affinity
$\exp\{-(\sqrt{\mu_n}-\sqrt{\mathbb EK_n})^2/2\}\to1$.
\end{proof}
\section{Power rates and first-order extensions}\label{sec:powers}
\begin{theorem}\label{thm:powers}
Fix $\gamma>0$ and give label $i$ the rate $(n+1-i)^\gamma$.
Define
\[
 d=\Gamma(1+1/\gamma),\quad c_*=d^\gamma,\quad
 p_\gamma(x)=\gamma c_*e^{\gamma x}\exp\{-c_*e^{\gamma x}\},\quad
 B_\gamma=\sum_{r\ge1}\frac{p_\gamma^{*r}(0)}r .
\]
All conclusions of Theorem~\ref{thm:main} hold with
$\mu_n=(1+B_\gamma)\log n$. The constants may depend on $\gamma$.
\end{theorem}
\begin{proof}
In terminal coordinates the rates are $i^\gamma$. We verify the
changes to each of the two estimates used in the proof.

\emph{Shells.}
Use common rate $h^\gamma$ on $i\le h$ and $n^\gamma$ in the two-color
bulk marking. For $t=Mh^{-\gamma}$ the expected number of survivors is
at most $\int_0^\infty e^{-t x^\gamma}\,dx=d h M^{-1/\gamma}<h/8$
when $M$ is sufficiently large. Thus the source targeting the maximum in
a shell has conditional marking probability at least $e^{-M}$ on the
good clock event. At $t=m_0 h^{-\gamma}$ choose $m_0>0$ small enough
that $e^{-m_0 2^\gamma}>3/4$. At least $2h$ candidate clocks then
have survival probabilities exceeding $3/4$ on small shells. Among
$i\in[h/2,h]$, the chance of a mark and a clock below this $t$ is at
least $2^{-\gamma}(1-e^{-m_0})$. These estimates give the same
exponential exceptional probabilities for the forbidden-path bound.
The bulk proof uses $h=n$ with the larger time threshold chosen to give
fewer than $n/8$ expected survivors and with
$\mathbb E N=\sum_{i\le n}(i/n)^\gamma/3=n/[3(1+\gamma)]+O(1)$.
The same combinatorial path inequalities prove Proposition~\ref{prop:trim}.

\emph{Insertion.}
At terminal rank $b$ put $t_b=c_* b^{-\gamma}$. For $t$ in a fixed
relative neighborhood of $t_b$, the infinite population integrals for
the count and total rate are
\[
   \int_0^\infty e^{-t x^\gamma}dx=d t^{-1/\gamma},\qquad
   \int_0^\infty x^\gamma e^{-t x^\gamma}dx
      =(d/\gamma)t^{-1-1/\gamma}.
\]
Replacing the integrals by the sums on the positive integers incurs
absolute errors $O(1)$ and $O_\gamma(1/t)$, respectively, by monotonicity
or unimodality. The truncation at $n$ incurs relative errors bounded by
$C_\gamma e^{-c_\gamma(n/b)^\gamma}$, by changing variable to
$t x^\gamma$ and integrating the exponential tail. Removing $s$ labels
costs at most $s$ and $s/(et)$. For $b\in I$ each error is
$o(\delta)$ relative to the corresponding integral for both choices
$A=\lceil e^{L^{1/4}}\rceil$ and $\lceil L^{64}\rceil$, and $s\le kR$.
For the rate sum, its centered log-moment generating function at
$|v|\le t/2$ is bounded above by
\[
 C v^2\sum_{j\ge1} j^{2\gamma} e^{-t j^\gamma/2}
      \le C_\gamma v^2 b/t^2 ,
\]
again by the integral and the maximum of a unimodal function.
Hence the count and the rate concentrate to relative accuracy $O(\delta)$
with exceptional probability $O_\gamma(e^{-c_\gamma\delta^2 b})$.
Use the brackets $(1\pm C_\gamma\delta)t_b$ with $C_\gamma$ chosen
large enough for the count to straddle $b\pm(s+2)$ on the good event.
On the insertion gaps $W=(1+O_\gamma(\delta))b/(\gamma t_b)$.
The ordered-simplex calculation now sandwiches the same joint demands
by multiplicative prefactor and exponent perturbations of
\[
 K(a,b)=\frac{\gamma c_*}{b}(a/b)^\gamma
            \exp\{-c_*(a/b)^\gamma\}.
\]
The normalized gap moments, additive error summation and disjoint
cycle enumeration are unchanged.

\emph{Traces and smoothing.}
Fix $0<v<1$ and conjugate the new kernel by the diagonal entries $a^v$.
The integral of a conjugated row, extended to the whole positive axis,
is
\[
 q_v=\frac{\Gamma(1+v/\gamma)}{\Gamma(1+1/\gamma)^v}<1.
\]
Strict log convexity of $\Gamma$ gives the inequality, using $\Gamma(1)=1$.
Unimodality bounds the row quadrature error by $O_\gamma(1/a)$.
The entries and their perturbation differences satisfy the same
$C_\gamma/b$ and $C_\gamma\eta/b$ bounds, since any fixed power of
$(a/b)$ is absorbed by the exponential at infinity. The continuum
increment is $p_\gamma(-w)$. Its tilt by $e^{-vw}$, normalized by
$q_v$, is bounded and has a finite first absolute moment. Coordinate
variation within the logarithmic cells gives relative perturbations of
order $O_\gamma(1/A)$ in the prefactor and the exponential argument.
Thus the collision, interval-boundary, factorial-moment and normal
estimates apply with $B_\gamma$. Finally $N$ again has a positive
limiting linear density, so Section~\ref{sec:finish} applies with a
Chernoff cutoff below half its limiting mean density.
\end{proof}

For ordinary Sukhatme weights the coefficient in \eqref{eq:constant}
can be evaluated by a rapidly convergent real integral. In general let
\[
 M_\gamma(z)=\frac{\Gamma(1+z/\gamma)}{d^z},\qquad v=1/2.
\]
Fourier inversion of the tilted density gives
\begin{equation}\label{eq:fourier-B}
 B_\gamma=-\frac1\pi\int_0^\infty\log|1-M_\gamma(v+it)|\,dt .
\end{equation}
Indeed the transform has modulus at most $q_v<1$ and has an integrable
exponential tail by Stirling's formula on a vertical line. Integrating
the absolutely summable series of powers divided by $r$ therefore
recovers the convolution series. Numerical quadrature yields
$B_1\approx0.6408032948$; \eqref{eq:constant} is the definition used
in the theorem.

\begin{corollary}[A transfer for first-order laws]\label{cor:transfer}
Suppose the terminal rates $\lambda_{n,i}$ are nondecreasing in $i$ and
there exist fixed $C\ge1$ and $0<\alpha\le\beta$ such that
\[
 C^{-1}(j/i)^\alpha\le\lambda_{n,j}/\lambda_{n,i}
       \le C(j/i)^\beta\qquad(1\le i\le j\le n).
\]
Suppose also that, for each fixed $r$, the number $C_{n,r}$ of
$r$-cycles satisfies $C_{n,r}/\log n\to b_r'$ in $L^2$. Then
$\sum_r b_r'<\infty$ and $K_n/\log n\to 1+\sum_r b_r'$ in $L^2$.
In particular the uniformly endpoint-regular arrays of positive index
$\gamma$ satisfying (ER1)--(ER3) of \cite{Short} have coefficient
$1+B_\gamma$.
\end{corollary}
\begin{proof}
Use $\lambda_{n,h}$ as the common rate on $i\le h$. For each fixed small
$\varepsilon>0$, the first $\varepsilon h$ labels contribute at most
$\varepsilon h$ expected survivors at time $M/\lambda_{n,h}$.
For $\varepsilon h<i\le h$ their survival probabilities are at most
$\exp(-M\varepsilon^\beta/C)$.
For $i>h$ their sum is at most
$h\int_1^\infty \exp(-M x^\alpha/C)\,dx$.
Choose $\varepsilon$ small and then $M$ large to give at most $h/8$
expected survivors altogether. At a sufficiently small fixed time
$m_0/\lambda_{n,h}$ the first $2h$ labels have survival probability at
least $3/4$. Labels $i\in[h/2,h]$ supply a positive fraction of short
marked clocks and the global red count has mean comparable to $n$.
Consequently the physical-mass and factorial inequalities of
Section~\ref{sec:shells} give $\|D_{>u}\|_2\le C'(1+\log n)/\sqrt u$.
In particular $D$ has $L^2$ norm $O(1+\log n)$, counting fixed points
by the shell crossing and bulk bounds. At fixed $u$, cycles of length
at most $u$ hitting red have $L^2$ norm $O(1+\log u)$ by contraction.
The finite partial sums of the $b_r'$ are thus bounded by a common
constant, and all terms are nonnegative. Add the uniform count, for
which $V_N/\log n\to1$ in $L^2$, take $n\to\infty$, and then $u\to\infty$.
For the final assertion, the full-array Potter bound and the joint
fixed-length factorial moments in \cite{Short} supply the two hypotheses.
The endpoint kernel there is reflected under reversal of the log
increment, which preserves every convolution at zero.
\end{proof}

\paragraph{Scope and provenance.}
These results address the total-cycle part of the questions in
\cite{CDK,BCD}. The order of the permutation involves a further
least-common-multiple statistic. A full fluctuation law for arrays
with general slowly varying endpoint factors also remains open here.
OpenAI Codex generated the new proof and manuscript draft and assisted
its internal checks. The development used the previously documented
Luce research program and the cited mathematical literature.

\end{document}